\documentclass[11pt]{article}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{
  pdftitle={A CM formal logarithm and a supercongruence of Z.-H. Sun},
  pdfauthor={Huimin Zheng},
  pdfsubject={Number Theory},
  pdfkeywords={Apery-like numbers, supercongruences, formal groups, CM modular forms,
  machine-checked proof}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_{(p)}}
\newcommand{\chiD}{\chi_{-4}}

\title{A CM formal logarithm and a supercongruence of Z.-H. Sun}
\author{Huimin Zheng\thanks{ORCID: 0009-0004-8605-2713.}\\[2pt]
\small Anhui Science and Technology University, China\\
\small \texttt{zhenghm@ahstu.edu.cn}}
\date{4 October 2026}

\begin{document}
\maketitle

\begin{abstract}
Let
\[
G_n=\sum_{k=0}^n4^k\binom{2n-2k}{n-k}^{2}\binom{2k}{k}.
\]
We prove an all-depth supercongruence conjectured by Z.-H. Sun for the
half-indices $G_{(mp^r-1)/2}$ at primes $p\equiv1\pmod4$.  The point is not
a termwise binomial expansion.  The formal logarithm
\(
\ell(v)=\sum_{n\ge0}G_nv^{2n+1}/(2n+1)
\)
becomes, under the strict integral parameter
$v=\sqrt{\lambda(4z)}/4$, the Eichler integral of the weight-three CM
newform $\eta(4z)^6$.  Its exact Hecke recurrence therefore transfers to
the coefficients of $\ell$, giving the conjecture for every positive odd
$m$, including $p\mid m$, and every $r\ge2$.  We give the parameter and
transfer argument explicitly and record the inert-prime congruence supplied
by the same formal group.  The complete sequence theorem has also been
kernel-checked in Lean~4 without custom mathematical axioms or proof
placeholders.
\end{abstract}



\section{Introduction}

Z.-H. Sun introduced the Ap\'ery-like sequence
\begin{equation}\label{eq:Gdef}
G_n=\sum_{k=0}^n4^k\binom{2n-2k}{n-k}^{2}\binom{2k}{k}
\end{equation}
and proposed a collection of congruences for it in \cite{Sun2020}.  Some
congruences from the same paper have subsequently been treated by direct
binomial and harmonic-sum methods; see, for example, \cite{MaoZhaosong}.
Constant-term representations place this sequence in the wider setting of
sporadic Ap\'ery-like sequences \cite{Gorodetsky}.  The conjecture considered
here has a different shape: its indices, rather than its summation range,
are multiplied by successive powers of a prime.

For a positive odd integer $N$, write
\[
H(N)=G_{(N-1)/2}.
\]
Sun's Conjecture~2.7 predicts a Hecke-shaped recurrence for $H(mp^r)$.
The coefficient in that recurrence already suggests the Gaussian CM field,
because, when $p=x^2+4y^2$,
\[
4x^2-2p=(x+2iy)^2+(x-2iy)^2.
\]
The missing link is that the sequence itself occurs in an integral local
coordinate for the CM form $\eta(4z)^6$.

Our main result is the following.

\begin{theorem}\label{thm:main}
Let $p\equiv1\pmod4$ be prime and suppose
$p=x^2+4y^2$ with $x,y\in\Z$.  For every positive odd integer $m$ and every
$r\ge2$,
\begin{equation}\label{eq:Sun}
G_{(mp^r-1)/2}\equiv(4x^2-2p)G_{(mp^{r-1}-1)/2}
-p^2G_{(mp^{r-2}-1)/2}\pmod {p^r}.
\end{equation}
No condition $p\nmid m$ is required.
\end{theorem}

The proof has three transparent components.  The defining convolution first
gives a hypergeometric generating function.  The strict integral parameter
\[
v(q)=\frac{\sqrt{\lambda(4z)}}4
=q\prod_{n\ge1}\left(\frac{1+q^{4n}}{1+q^{4n-2}}\right)^4
\]
then identifies the associated formal logarithm with an Eichler integral of
$\eta(4z)^6$.  Finally, the functional-equation lemma for one-dimensional
formal groups transports the exact Hecke relation through this change of
coordinate.  This explains simultaneously the coefficient $4x^2-2p$, the
three-term shape, the modulus $p^r$, and the fact that $p$ may divide $m$.

The transfer step is not specific to the sequence $G_n$.  In
Theorem~\ref{thm:transfer} we isolate a general coefficient statement: an
exact degree-two Hecke relation for a formal logarithm survives every strict
integral change of parameter and yields all-depth congruences for its new
coefficients.  The sequence-specific work is therefore concentrated in the
explicit modular coordinate.  This separation makes the method applicable
to other Ap\'ery-like sequences once a comparable integral parametrization
is available.

The same argument at inert primes gives only the baseline modulus $p^r$;
Sun's Conjecture~2.6 predicts the stronger modulus $p^{2r-1}$.  Thus the
formal logarithm isolates exactly which part of that stronger conjecture is
not a formal consequence of the CM Hecke recurrence.

The argument below is self-contained apart from the standard
formal-group functional-equation lemma, whose precise coefficient form is
stated in Section~\ref{sec:transfer}.  In addition, a complete Lean~4
formalization independently checks the original finite-sum definition,
the theta-product identities, the CM coefficient recurrence, the coordinate
transfer, and all quantifiers in Theorem~\ref{thm:main}; see
Section~\ref{sec:formalization}.

\section{The generating series and the modular coordinate}

Put
\[
F(t)=\sum_{n\ge0}G_nt^n.
\]

\begin{lemma}\label{lem:gen}
As an identity of formal power series,
\begin{equation}\label{eq:gen}
F(t)=\frac{{}_2F_1(\frac12,\frac12;1;16t)}{\sqrt{1-16t}}.
\end{equation}
Consequently, for the modular lambda function,
\begin{equation}\label{eq:param}
F\!\left(\frac{\lambda(\tau)}{16}\right)
=\frac{\theta_3(\tau)^4}{\theta_4(\tau)^2}.
\end{equation}
\end{lemma}

\begin{proof}
Separating the two indices in the convolution \eqref{eq:Gdef} gives
\[
F(t)=\left(\sum_{j\ge0}\binom{2j}{j}^2t^j\right)
       \left(\sum_{k\ge0}\binom{2k}{k}(4t)^k\right).
\]
The factors are respectively
${}_2F_1(\frac12,\frac12;1;16t)$ and $(1-16t)^{-1/2}$.
Equation \eqref{eq:param} follows from
\[
{}_2F_1\!\left(\tfrac12,\tfrac12;1;\lambda(\tau)\right)
=\theta_3(\tau)^2,
\qquad
1-\lambda(\tau)=\frac{\theta_4(\tau)^4}{\theta_3(\tau)^4}.
\]
\end{proof}

Define the odd formal series
\begin{equation}\label{eq:ell}
\ell(v)=\sum_{n\ge0}\frac{G_n}{2n+1}v^{2n+1}.
\end{equation}
Thus $\ell'(v)=F(v^2)$.  We use $q=e^{2\pi iz}$ and put
\begin{equation}\label{eq:vq}
v(q)=\frac{\sqrt{\lambda(4z)}}4.
\end{equation}

\begin{lemma}\label{lem:integral-parameter}
The parameter $v(q)$ is strict and integral:
\begin{equation}\label{eq:vproduct}
v(q)=q\prod_{n\ge1}
\left(\frac{1+q^{4n}}{1+q^{4n-2}}\right)^4
\in q+q^3\Z[[q^2]].
\end{equation}
Its compositional inverse belongs to $v+v^3\Z[[v^2]]$.
\end{lemma}

\begin{proof}
The product is the usual product expansion of
$\theta_2(4z)^2/(4\theta_3(4z)^2)$.  Every factor on the right of
\eqref{eq:vproduct} is a unit in $1+q^2\Z[[q^2]]$, so the asserted
integrality and parity follow.  A series $q+q^2\Z[[q]]$ has a unique
compositional inverse over $\Z$ by recursive coefficient comparison.  Since
$v(q)$ is odd, uniqueness also makes the inverse odd.
\end{proof}

\begin{proposition}\label{prop:log}
Write
\[
\eta(4z)^6=\sum_{n\ge1}a_nq^n.
\]
Then
\begin{equation}\label{eq:logidentity}
\ell(v(q))=\sum_{n\ge1}\frac{a_n}{n}q^n.
\end{equation}
\end{proposition}

\begin{proof}
The classical differential identity
\[
q\frac{d}{dq}\lambda(4z)
=2\theta_3(4z)^4\lambda(4z)(1-\lambda(4z))
\]
gives
\[
q\frac{dv}{dq}=v(q)\theta_4(4z)^4.
\]
Using Lemma~\ref{lem:gen}, the chain rule, and
$v=\theta_2(4z)^2/(4\theta_3(4z)^2)$, we obtain
\begin{align*}
q\frac{d}{dq}\ell(v(q))
 &=F(v(q)^2)\,q\frac{dv(q)}{dq}\\
 &=\frac{\theta_3(4z)^4}{\theta_4(4z)^2},
   v(q)\theta_4(4z)^4\\
 &=\frac{\theta_2(4z)^2\theta_3(4z)^2\theta_4(4z)^2}{4}
 =\eta(4z)^6,
\end{align*}
where the last equality is Jacobi's identity
$\theta_2\theta_3\theta_4=2\eta^3$.  Both sides of
\eqref{eq:logidentity} have zero constant term, so formal integration proves
the proposition.
\end{proof}

\section{The CM coefficient recurrence}

The eta product
\[
f(z)=\eta(4z)^6=\sum_{n\ge1}a_nq^n
\]
is the normalized newform of weight $3$, level $16$, and character
$\chiD$.  It has complex multiplication by $\Q(i)$.  One convenient theta
description is
\begin{equation}\label{eq:thetaCM}
\eta(4z)^6=
\sum_{u,v\in\Z}\bigl((4u+1)^2-4v^2\bigr)
q^{(4u+1)^2+4v^2}.
\end{equation}
It is the theta series of the Hecke character of $\Q(i)$ of infinity type
$2$ and conductor $(2)$.

\begin{proposition}\label{prop:hecke}
For every odd prime $p$ and every $n\ge1$,
\begin{equation}\label{eq:hecke}
a_{pn}-a_pa_n+\chiD(p)p^2a_{n/p}=0,
\end{equation}
where $a_{n/p}=0$ if $p\nmid n$.  Moreover,
\begin{equation}\label{eq:ap}
a_p=\begin{cases}
4x^2-2p,&p=x^2+4y^2\equiv1\pmod4,\\
0,&p\equiv3\pmod4.
\end{cases}
\end{equation}
\end{proposition}

\begin{proof}
The Euler factor of the normalized CM eigenform is
\[
1-a_pT+\chiD(p)p^2T^2.
\]
Multiplicativity of the Hecke-character theta series gives
\eqref{eq:hecke}.  If $p\equiv3\pmod4$, the prime is inert in $\Q(i)$ and
$a_p=0$.  If $p=x^2+4y^2$ is split, choose the corresponding primary
Gaussian generator $\pi=x+2iy$.  The coefficient is
\[
\pi^2+\bar\pi^2=2(x^2-4y^2)=4x^2-2p.
\]
This is independent of the signs of $x$ and $y$.
\end{proof}

\section{Integral transfer of the Hecke recurrence}\label{sec:transfer}

We state the formal-group input in exactly the form used below.  It is the
coefficient version of the functional-equation lemma; see
\cite[Proposition~3 and Theorem~6]{LiLong}.

\begin{theorem}[strict-coordinate transfer]\label{thm:transfer}
Let $p$ be odd.  Suppose
\[
L(q)=\sum_{n\ge1}\frac{a_n}{n}q^n,
\qquad
\ell(v)=\sum_{n\ge1}\frac{b_n}{n}v^n
\]
are related by $\ell(v(q))=L(q)$, where
$v(q)\in q+q^2\Zp[[q]]$.  If $A,B\in\Zp$ and
\begin{equation}\label{eq:functional}
L(q)-\frac{A}{p}L(q^p)+B L(q^{p^2})\in\Zp[[q]],
\end{equation}
then, for every $m\ge1$ and $r\ge2$,
\begin{equation}\label{eq:transfer}
b_{mp^r}-A b_{mp^{r-1}}+p^2B b_{mp^{r-2}}\equiv0\pmod {p^r}.
\end{equation}
The conclusion does not require $p\nmid m$.
\end{theorem}

\begin{proof}[Explanation of the input]
Equation \eqref{eq:functional} is the functional-equation criterion for
$\ell$ to be the logarithm of a one-dimensional formal group over $\Zp$.
In Cartier notation its only nonzero parameters are
\[
\mu_0=A,\qquad \mu_1=-pB.
\]
The Cartier coefficient congruence is therefore
\[
b_{mp^r}\equiv\mu_0b_{mp^{r-1}}+p\mu_1b_{mp^{r-2}}\pmod {p^r},
\]
which is \eqref{eq:transfer}.  A strict change of coordinate over $\Zp$
does not change the formal group or these congruences.  The statement is
valid for every $m$ because the Cartier congruence is indexed by all
positive integers, not only the $p$-primitive ones.  This is the content of
the cited functional-equation and transfer results.
\end{proof}

We now verify the functional equation rather than hiding it in the
formal-group citation.

\begin{lemma}\label{lem:functional}
For every odd prime $p$,
\begin{equation}\label{eq:integrality}
L(q)-\frac{a_p}{p}L(q^p)+\chiD(p)L(q^{p^2})
\in\Zp[[q]],
\qquad
L(q)=\sum_{n\ge1}\frac{a_n}{n}q^n.
\end{equation}
\end{lemma}

\begin{proof}
If $p\nmid N$, the coefficient $a_N/N$ of $q^N$ is $p$-integral.  If
$N=pn$, then the coefficient of $q^N$ in the left-hand side of
\eqref{eq:integrality} is
\[
\frac{a_{pn}-a_pa_n+\chiD(p)p^2a_{n/p}}{pn},
\]
which vanishes by \eqref{eq:hecke}.  This treats every exponent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:log}, the two logarithms in
Theorem~\ref{thm:transfer} are related through the strict integral
parameter of Lemma~\ref{lem:integral-parameter}.  Lemma~\ref{lem:functional}
allows us to take
\[
A=a_p,\qquad B=\chiD(p).
\]
In the logarithm \eqref{eq:ell}, $b_N=0$ for even $N$, while
\[
b_N=G_{(N-1)/2}\qquad(N\text{ odd}).
\]
For $p\equiv1\pmod4$, Proposition~\ref{prop:hecke} gives
$B=1$ and $A=4x^2-2p$.  Substituting an odd $m$ into
\eqref{eq:transfer} gives exactly \eqref{eq:Sun}.
\end{proof}

\begin{corollary}\label{cor:inert}
If $p\equiv3\pmod4$ is prime, then for every positive odd $m$ and every
$r\ge2$,
\[
G_{(mp^r-1)/2}\equiv p^2G_{(mp^{r-2}-1)/2}\pmod {p^r}.
\]
\end{corollary}

\begin{proof}
Here $a_p=0$ and $\chiD(p)=-1$.  Apply
Theorem~\ref{thm:transfer} and move its last term to the other side.
\end{proof}

\begin{remark}
Corollary~\ref{cor:inert} has the same two-step shape as Sun's
Conjecture~2.6, but that conjecture asks for the stronger modulus
$p^{2r-1}$.  Nothing in the general strict-coordinate transfer theorem
supplies the additional $r-1$ powers of $p$.
\end{remark}

\section{Machine-checked verification}\label{sec:formalization}

The full statement of Theorem~\ref{thm:main} has been formalized in
Lean~4.34.1 against a fixed mathlib revision.  The terminal declaration is
\[
\texttt{Sun27.sunConjecture27 : Sun27.SunConjecture27}.
\]
Its expanded type quantifies over every prime $p\equiv1\pmod4$, every
$x,y\in\Z$ satisfying $p=x^2+4y^2$, every positive odd $m$, and every
$r\ge2$, and concludes the divisibility form of \eqref{eq:Sun} for the
original finite-sum definition \eqref{eq:Gdef}.  In particular, the formal
statement retains the case $p\mid m$.

The formal proof does not take the modular parametrization or the Hecke
recurrence as custom axioms.  It reconstructs the required formal power
series, theta and Jacobi product identities, Gaussian coefficient
recurrence, integral coordinate transfer, and final extraction of the
original sequence.  The final native compilation exits successfully, and
the transitive axiom audit reports only Lean's standard logical principles
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; the
audited sources contain no \texttt{sorry}, \texttt{admit}, custom
mathematical axiom, or skipped kernel check.

The current certification freezes 431 source, configuration, log, and
compiled-evidence files by SHA-256.  A public archive of the full proof is unavailable pending clarification of redistribution terms for a Jacobi-triple-product dependency.

\section*{Exact diagnostic computation}

Exact rational power-series computations were also used during discovery.
They verify through $q^{99}$ that the parameter \eqref{eq:vproduct} is
integral and odd, that
\[
q\frac{d}{dq}\ell(v(q))=\eta(4z)^6,
\]
and that \eqref{eq:ap} holds for every odd prime below $100$.  These finite
checks are diagnostics only and are not used as substitutes for any step of
the proof.

\section*{Use of generative artificial intelligence}

OpenAI Codex developed the proof and its Lean formalization and was used to prepare the manuscript. The text was generated primarily by AI. No part of this contribution has been checked and understood by a human at the time of submission.

\section*{Declarations}

\noindent\textbf{Funding.} No funding was received for this work.

\noindent\textbf{Competing interests.} The author declares no competing
interests.

\noindent\textbf{Data and code availability.} Exact diagnostic programs are
available at the
\href{https://github.com/huiminZheng-collab/sun-conjecture-2-7-proof-candidate}
{public project repository}.  The complete Lean verification is currently
certified in the fixed research workspace. This submission does not include the Lean sources.

\end{document}